\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Minimum auxiliary counts in Horn proofs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={A Galois Classification of Minimum Auxiliary Counts in Horn Proofs},
  pdfkeywords={definite Horn rules, polynomial predicates, finite fields, Galois groups, matroids}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Cyc}{\mathcal C}
\newcommand{\1}{\mathbf 1}
\newcommand{\spn}{\operatorname{span}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\cl}{cl}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{A Galois Classification of Minimum\\ Auxiliary Counts in Horn Proofs}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Given a list of integer linear forms, how many auxiliary predicates are needed to derive every implication between their zero tests? We allow definite Horn rules with at most $k$ premises. Each auxiliary predicate is defined by simultaneous polynomial equations of degree at most $D$ in the original variables. Both rules and equations may be chosen anew over each field. For fixed $k\ge2$ and $D\ge1$, outside finitely many characteristics the minimum over $\F_{p^j}$ is an order-reversing function of the cyclic subgroup generated by the $j$th power of Frobenius in a finite Galois group. For each $k\ge3$ every such law occurs up to an additive constant, with a suitable fixed $D$ and a single visible closure. The key construction has rank $k+1$ and requires one auxiliary if a given polynomial has no root and two if it has a root. In this rank the sharp common modulus for failure of the one-auxiliary budget is $\lcm(1,\ldots,D)$, with no lower bound on the size of the finite base field.
\end{abstract}

\noindent\textbf{Keywords.} Definite Horn rules, auxiliary predicates, finite fields, Frobenius elements, represented matroids, bounded-degree equations.

\section{A minimum that changes with the field}

Can a field extension make a proof more expensive even when it changes none of the implications to be proved? For linear equations the implication table is determined by ranks, which are invariant under scalar extension. The intermediate predicates in a proof can behave differently.

For example, consider rules with at most three premises and allow quadratic equations to define auxiliary predicates. There is a single integer matrix $L$ with four columns for which the visible implications stay fixed and the minimum number of auxiliary predicates satisfies
\begin{equation}\label{eq:opening}
 A_{3,2}(L;\F_{p^j})=
 \begin{cases}
 1 & p\equiv3\pmod4\ \text{and }j\text{ is odd},\\
 2 & p\equiv1\pmod4\ \text{or }j\text{ is even}
 \end{cases}
 \qquad (p>2^{210}).
\end{equation}
The bound on $p$ is only sufficient. The same matrix requires one auxiliary over $\Q$ and two over $\Q(i)$. In each case the distinction is whether $-1$ is a square. Even complete freedom to rewrite the rules cannot remove the increase.

\subsection{What is being minimized?}

Let $L=(\ell_i)_{i\in E}$ be a finite labelled list of linear forms on $V=K^n$. A visible label $i$ means $\ell_i(x)=0$. For $S\subseteq E$, put
\[
 \cl_L(S)=\{i\in E:\ell_i\in\spn_K\{\ell_s:s\in S\}\}.
\]
This is exactly the set of visible tests true everywhere on the common kernel of $S$. We identify a visible label with its form when writing a rule. For an integer list we map the coefficients to $K$.

Fix integers $k\ge2$ and $D\ge1$. A presentation adds finitely many auxiliary labels. Each means the common zero set of a finite collection of polynomials in $K[x_1,\ldots,x_n]$ of total degree at most $D$. A collection counts as one label, regardless of its length. There are no new coordinates. The empty collection defines $V$, and $1=0$ defines the empty set.

A rule $B\to b$ has one head and a set of at most $k$ premises, visible or auxiliary. The empty body is allowed. The rule is \emph{sound} if the intersection of its premise sets is contained in the head set, on all of $V$. Starting with visible labels $S$ only, repeatedly add heads whose premises are present until no label can be added. A presentation is \emph{complete} if its rules are sound and the final visible set is $\cl_L(S)$ for every $S\subseteq E$. Cycles, alternative derivations and arbitrary reuse of auxiliaries are allowed.

Write $A_{k,D}(L;K)$ for the minimum number of auxiliary labels in a complete presentation. Neither the number of rules nor the number of equations is charged. Even the rule list may depend on $K$. We call the list simple if its forms are nonzero and pairwise nonproportional. It is connected if its labels are linked by chains of intersecting circuits, where a circuit is a minimally dependent sublist.

\subsection{Classification}

For a finite group $G$, let $\Cyc(G)$ denote the set of conjugacy classes of cyclic subgroups, including the trivial subgroup. Write $[H]\le[J]$ if $H$ is contained in a conjugate of $J$. If $M/\Q$ is finite Galois with group $G$, put
\[
 \xi_{p,j}=[\langle\Frob_p^j\rangle]\in\Cyc(G)
\]
for $p$ unramified in $M$ and $j\ge1$. We use arithmetic Frobenius. Its choice within the conjugacy class is immaterial. A function $\psi$ is order-reversing if $[H]\le[J]$ implies $\psi([H])\ge\psi([J])$.

\begin{theorem}[Minimum auxiliary counts across characteristics]\label{thm:main}
For a fixed integer list $L$ and fixed $k\ge2$, $D\ge1$, there exist $M/\Q$ as above, a finite set of primes $S$, and an order-reversing function $\psi:\Cyc(G)\to\Z_{\ge0}$ such that
\begin{equation}\label{eq:necessary}
 A_{k,D}(L;\F_{p^j})=\psi(\xi_{p,j})
       \qquad(p\notin S,\ j\ge1).
\end{equation}
Conversely, fix $k\ge3$, such a Galois extension, and any order-reversing integer function on $\Cyc(G)$. Normalize the function by subtracting its minimum. If the normalized function $\psi$ has maximum $t>0$, then a single simple connected integer list $L$ of rank $(k+1)t$ and a single degree bound $D$ satisfy
\begin{equation}\label{eq:converse}
 A_{k,D}(L;\F_{p^j})=t+\psi(\xi_{p,j})
       \qquad(p\notin S,\ j\ge1)
\end{equation}
for some finite $S$. The labelled visible closure is constant on this entire range. A normalized constant function is realized with no auxiliaries by a rank-two triangle.
\end{theorem}

Thus for each fixed width $k\ge3$, when each list has its own fixed $D$, the two classes of functions coincide up to an additive constant and deletion of finitely many \emph{whole characteristics}. The statement makes no optimality claim for the shift or for the rank. A sufficient degree is specified in Section~\ref{sec:classify}.

\begin{theorem}[A polynomial root test]\label{thm:root}
Fix $k\ge3$. Let $f\in\Q[T]$ have degree $d\ge2$ and no rational root. Fix $D\ge d$. There is a simple connected integer list $L$ of rank $k+1$ and a finite set of primes $S$ such that over every field $K$ of characteristic zero or positive characteristic outside $S$,
\begin{equation}\label{eq:root}
 A_{k,h}(L;K)=1+\1_{\{f\text{ has a root in }K\}}
                    \qquad (d\le h\le D).
\end{equation}
For $1\le h<d$ at least two auxiliaries are necessary. All visible ranks are constant over these fields.
\end{theorem}

Rank $k+1$ is the first possible rank for a positive cost at width $k$. In rank at most $k$, each input has a basis small enough to serve as the body of a rule for every consequence. Corollary~\ref{cor:jump} shows that the cost below degree $d$ can be made arbitrarily large by varying the list at this same rank.

\begin{theorem}[Sharp common modulus]\label{thm:period}
Let $D\ge1$ and $M_D=\lcm(1,\ldots,D)$. For each $k\ge2$, every finite field $\F_q$ and every rank-$(k+1)$ list $L$ over $\F_q$, the truth of
\[
                        A_{k,D}(L;\F_{q^j})>1
\]
depends only on $\gcd(j,M_D)$ for every $j\ge1$. For each fixed $k\ge3$, every positive integer with this property for all such lists is a multiple of $M_D$. This divisibility remains necessary if only reductions of fixed integer lists are considered and finitely many characteristics may be excluded separately for each list.
\end{theorem}

The gcd classes are the full Frobenius progressions of~\cite[Section~1.3.3]{Fried}. The modulus here concerns a single threshold. Individual lists can have a smaller modulus. At width two we claim the forward implication of Theorem~\ref{thm:main} and the modulus bound, leaving sharpness open.

\subsection{Prior work and proof strategy}

Extra attributes can shorten dependency systems~\cite{FJT}. Rudolph~\cite{Rudolph} compares representations of closure operators, including extended implications. Bhattacharya et al.~\cite{BDMT} study clause minimization with restricted introduction of new variables. B\'erczi, Boros and Makino~\cite{BBM} study Horn representations of matroids, including minimization using circuits. Here the quantity being minimized counts additional predicates with a degree bound on their defining equations.

The distinction between specified rules and optimal rules is essential. In~\cite[Example~6.4]{LiHorn} the feasibility of a prescribed quadratic interpretation also detects whether $-1$ is a square. There, with unrestricted visible width, the visible rules alone already suffice after redesign. Theorem~\ref{thm:root} forces the change in the minimum even after every admissible redesign at the specified width.

The control-field argument in~\cite[Section~4]{LiImp} classifies families of implications. In Section~\ref{sec:nec} we apply this method to cost thresholds using the least interpretation of~\cite[Sections~6--7]{LiHorn}. The converse needs an additional construction. Section~\ref{sec:completion} arranges that only selected bases need help. Section~\ref{sec:surface} uses interpolation to force any one auxiliary serving all these bases to contain a prescribed hypersurface. Section~\ref{sec:classify} then connects the lists and adds their costs. Section~\ref{sec:period} reduces a one-auxiliary test to univariate equations over every finite base field. Section~\ref{sec:example} gives a reproducible matrix for~\eqref{eq:opening}.

\section{Why the count is order-reversing}\label{sec:nec}

\subsection{Two restrictions of a presentation}

Suppose $K\subseteq K'$ and $L$ is defined over $K$. Restrict a presentation over $K'$ to points of $K^n$. For each auxiliary equation, express its coefficients in a $K$-basis of their finite-dimensional $K$-span in $K'$. Equating each component to zero gives simultaneous equations over $K$ with the same degree bound. This preserves every rule and does not split an auxiliary label. Since the visible ranks are unchanged,
\begin{equation}\label{eq:extension}
                  A_{k,D}(L;K)\le A_{k,D}(L;K').
\end{equation}
This proof works even for infinite extensions.

A second restriction removes redundant coordinates. Write $V=U\oplus N$, where $N$ is the common kernel of all visible forms. Restriction to $U$ preserves soundness and all visible dependencies. Conversely, pullback along the projection onto $U$ preserves the degree bound and all rules. Hence the minimum on $U$ is the original minimum. We may take the ambient dimension to be the rank of $L$ whenever convenient.

\subsection{From finitely many rules to a field sentence}

We record the parts of the least-interpretation argument of~\cite[Theorem~6.1 and Proposition~6.2]{LiHorn} needed below. A \emph{skeleton} specifies labels and rules, leaving auxiliary meanings open. Call it conservative if its final visible labels agree with $\cl_L(S)$ on all visible inputs $S$. This is a finite test on the rules and the visible ranks. Call it feasible if there are permitted meanings making every rule sound.

A budget $a$ gives finitely many skeletons since we can pad with unused labels and ignore duplicate rules. There is also a bound $a_0=|E|2^{|E|}$ valid over all fields. For each input, build its conjunction by a chain of binary rules, using fresh auxiliary labels for successive prefixes. A prefix is defined by all its linear equations. Give the resulting conjunction every visible consequence, using direct rules for empty sets and singletons. This is sound and completes each input.

For $Y\subseteq V$ let $\nu_D(x)$ be the vector of monomials of degrees $0$ through $D$ at $x$, of length $N_D=\binom{n+D}{D}$. Write
\[
 C_D(Y)=\{x:\nu_D(x)\in\spn_K\nu_D(Y)\}.
\]
This is the finite-degree Zariski closure studied by Nie and Wang~\cite{NW}. The annihilator of this span gives all degree-at-most-$D$ equations vanishing on $Y$. Thus $C_D(Y)$ is the smallest permitted set containing $Y$, with $C_D(\varnothing)=\varnothing$ because the constant coordinate is one.

Keep visible sets fixed and start each auxiliary set at $\varnothing$. Update all auxiliary sets simultaneously by
\begin{equation}\label{eq:least}
 X_z^{r+1}=C_D\left(X_z^r\ \cup
               \bigcup_{B\to z}\ \bigcap_{b\in B}X_b^r\right),
\end{equation}
where an empty intersection is $V$. All iterates are $C_D$-closed. A strict increase therefore raises at least one monomial-span dimension, so after $aN_D$ updates the sets are stationary. Every solution of the auxiliary-head rules contains each iterate, by induction. The stationary sets themselves satisfy those rules. A failure of a visible-head rule there persists upon enlargement of the auxiliary sets. This proves the feasibility test, even for cyclic skeletons.

Membership in $C_D(Y)$ is witnessed by a linear combination of the evaluations at $1$ to $N_D$ points in $Y$. Iterating this description and exhibiting a point violating a visible-head rule gives a first-order ring sentence for infeasibility. For an integer list the sentence has integer coefficients. Outside finitely many characteristics all visible ranks equal their rational values, by the minor test. For each $0\le a<a_0$ take the conjunction of infeasibility sentences over all conservative skeletons with budget $a$. The result expresses exactly $A_{k,D}>a$ throughout this range of fields.

\subsection{One control field for all extension degrees}

\begin{proof}[Proof of the necessary direction of Theorem~\ref{thm:main}]
By Ax's theorem~\cite[Theorem~12]{Ax}, over finite fields each of these sentences is equivalent, with at most finitely many exceptional finite fields, to a Boolean combination of assertions that univariate integer polynomials have roots. Discard the characteristics of all exceptional fields. Remove constant tests and take square-free parts over $\Q$, clearing denominators and excluding primes at which these replacements can change a test.

Take for $M$ the compositum of the splitting fields of all remaining tests, using $\Q$ for the empty family. Exclude ramification, primes dividing leading coefficients and primes at which distinct roots of any test coalesce. At every remaining $p$, reduction identifies the roots with those over $\overline{\F}_p$, with arithmetic Frobenius acting by $x\mapsto x^p$ for a chosen prime above $p$. Thus a reduced root belongs to $\F_{p^j}$ precisely when it is fixed by $\Frob_p^j$. Existence of a fixed root depends only on $\xi_{p,j}$. Summing the Boolean threshold values gives a function $\psi$ satisfying~\eqref{eq:necessary}.

For $[H]\le[J]$ choose cyclic representatives with $H\le J$. By Chebotarev's theorem~\cite[Chapter~3]{Serre} there is an unexcluded prime with Frobenius conjugate to a generator of $J$. Its $[J:H]$th power generates a conjugate of $H$. Apply~\eqref{eq:extension} to the corresponding extension of $\F_p$ to get $\psi([J])\le\psi([H])$. This argument deals with arbitrary negations in the Boolean combinations.
\end{proof}

In particular, for a fixed $j$ the natural density of primes giving cost $a$ is
\[
             \frac{|\{g\in G:\psi([\langle g^j\rangle])=a\}|}{|G|}.
\]
For joint conditions at several degrees one imposes all the conditions on the same element $g$.

\section{Leaving only selected bases to be proved}\label{sec:completion}

We now prepare the converse. We want several inputs at which no deduction can start without an auxiliary. All other inputs should admit complete proofs using only visible labels. This section achieves that separation by adding finitely many rational forms.

Fix $k\ge3$. Under all sound visible rules of width at most $k$, a set is stable precisely when it contains the closures of all its subsets of size at most $k$. This is the matroid $k$-closedness condition of Falk~\cite{Falk}. We shall prescribe every stable set that fails to be closed.

Work in the dual of $\Q^{k+1}$ and identify each nonzero form with its projective point when scaling is irrelevant. Start with a core consisting of one form $w$ and pairwise disjoint sets $T_1,\ldots,T_m$ of $k$ labels, with $m\ge2$. Require that
\[
                 H_i=\{w\}\cup T_i
\]
be bases. Each $k$-subset of an $H_i$ must span no core label outside that subset. Call the projective hyperplanes spanned by these $k$-subsets forbidden. A point outside their union is regular. In the example of~\eqref{eq:opening} each $T_i$ is a triple and the forbidden hyperplanes are projective planes.

\begin{lemma}[Finite completion]\label{lem:completion}
One can add finitely many regular rational points so that the list is simple and connected and the sound visible rules of width at most $k$ together give full closure on every input except the $H_i$. Each proper subset of any $H_i$ is closed. The assertions persist after clearing denominators and reducing outside finitely many characteristics, over arbitrary extensions.
\end{lemma}

\begin{proof}
\emph{Choosing the points.}
Choose a linear functional $\lambda$ on the dual space, nonzero on every core form, and write $A=\ker\lambda$. Normalize each core vector $b$ by $\lambda(b)=1$. The line joining points from distinct $T_i,T_j$ lies in no forbidden hyperplane, by the core assumption. Its intersection with the projectivization of $A$ can therefore be chosen regular. Indeed each forbidden hyperplane excludes only one point on that line, and making $\lambda$ nonzero on finitely many specified vectors is possible over $\Q$. Do this for all such pairs simultaneously.

For each pair from distinct $T_i,T_j$ choose a nonzero multiple $z$ of the normalized difference as a seed. For the pairs in a common $H_i$ choose nonzero multiples of their normalized differences and list them as $\delta_1,\ldots,\delta_N$, where $N=m\binom{k+1}{2}$. All of these vectors lie in $A$. Include the projective points represented by
\begin{equation}\label{eq:grid}
      z+c\sum_{\nu=1}^{N}\epsilon_\nu\delta_\nu,
                \qquad \epsilon_\nu\in\{0,1\},
\end{equation}
for each seed, keeping one label per point. A single nonzero $c\in\Q$ works. For each vector and each forbidden hyperplane the defining functional evaluated on~\eqref{eq:grid} is affine in $c$ with nonzero constant term. Only finitely many values are excluded.

For every added point $y$ and every $\delta_\nu$, flipping bit $\nu$ in any representation gives another added point $y'$ with $\delta_\nu\in\spn(y,y')$. The two points are distinct because $\delta_\nu$ lies in a forbidden hyperplane and $y$ does not. This property survives the removal of duplicates.

\emph{Checking all inputs.}
A basis of an input of rank at most $k$ fits in a single body. Consider a rank-$(k+1)$ input containing an added point $y$. It contains a core point $b_0$, since $A$ has dimension $k$. By normalization, the span of the input is
\[
 \langle b_0\rangle \oplus
 \spn\bigl(\{\text{added vectors supplied}\}\cup
                 \{b-b_0:b\text{ a supplied core vector}\}\bigr).
\]
The second summand lies in $A$ and has dimension $k$, so it is all of $A$. For each $b\ne b_0$ the difference is accessible in the span of derived labels in $A$. A seed follows from $b,b_0$ for a pair from distinct $T_i,T_j$. For a pair in a common $H_i$, use $y,b,b_0$ to deduce the neighbor $y'$ just constructed. The pair $y,y'$ spans the difference. We never need a separate label for the difference itself.

Consequently $k$ independent derived labels in $A$ give every added point. Each further core point follows from $b_0$ and either a seed or two neighbors spanning the required difference. The neighbor and core recovery steps use at most three premises each, which is where $k\ge3$ is used. A full-rank input made up of core labels and meeting at least two of the $T_i$ gives a seed immediately, reducing to the preceding case. The only remaining full-rank inputs are the $H_i$. Every $k$-subset of $H_i$ spans exactly its own labels in the completed list. Every smaller subset is an intersection of such closed subsets, so is itself closed.

\emph{Structure and reduction.}
The exclusions ensure simplicity. A form of $T_j$ for $j\ne i$ has all $k+1$ coordinates nonzero in the basis $H_i$, so together they make a circuit. These circuits connect all core labels. Each added point lies in a circuit with core labels. Finally clear denominators and retain every nonzero minor needed to preserve the finite rank table. The closure and the visible derivations depend only on that table.
\end{proof}

The construction uses at most $k^2\binom m2\,2^N$ added labels. The formula specifies a single rational list before any field of reduction is chosen. We next choose the core so that one auxiliary must satisfy many constraints at once.

\section{Forcing a root test with one auxiliary}\label{sec:surface}

Let $k,f,d,D$ be as in Theorem~\ref{thm:root}. Clear denominators in $f$ and retain its degree on reduction. Use coordinates $(x,y,z,\eta,w)$ on $K^{k+1}$, where $\eta$ consists of $k-3$ coordinates and is absent for $k=3$. Set
\[
 P(x,y)=y^d f(x/y),\qquad F(x,y,z,\eta,w)=P(x,y)+w^{d-1}z,\qquad W=\ker w.
\]
The nonzero leading coefficient excludes a projective zero of $P$ at $y=0$. Thus the existence of a projective zero is exactly the root test for $f$. The form $F$ is primitive and linear in $z$ over $K[x,y,\eta,w]$, since $w\nmid P$. In particular $F$ is irreducible.

Choose vectors
\[
 u_i=(a_i,b_i,-P(a_i,b_i),\eta_i,1),\qquad
 v_{i1},\ldots,v_{ik}\ \text{a basis of }W .
\]
Use the dual basis to $u_i,v_{i1},\ldots,v_{ik}$ as $H_i$, with common first row $w$ and remaining rows $T_i=\{t_{i1},\ldots,t_{ik}\}$. Removing $w$ leaves common kernel $Ku_i$. Removing $t_{ia}$ leaves common kernel $Kv_{ia}$. Thus any first rule producing an auxiliary from $H_i$ alone forces it to hold on at least one of these $k+1$ lines.

\subsection{How many bases suffice?}

Write $\pi(x,y,z,\eta,w)=(x,y)$ and put
\begin{equation}\label{eq:sizes}
 R=\binom{D+k}{k}-\binom{D-d+k}{k},\qquad
 B=\binom{D+k-1}{k-1},\qquad m\ge R+B-1 .
\end{equation}
The subtraction in $R$ removes the predetermined relations from multiples of $F$. With $m$ choices, one line per basis, at least $R$ of the lines are of type $Ku_i$ or at least $B$ are of type $Kv_{ia}$.

\begin{lemma}[Interpolation on two sets of lines]\label{lem:interp}
The parameters can be chosen over $\Q$ to satisfy the core assumptions of Lemma~\ref{lem:completion} and the following conditions over all fields of characteristic zero or sufficiently large characteristic.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $i$, the vectors $\pi v_{ia}$ are pairwise independent, and $P(\pi v_{ia})\ne0$ for each vector.
\item Every polynomial of degree at most $D$ vanishing on the lines $Ku_i$ for any $R$ distinct indices is divisible by $F$.
\item Every polynomial of degree at most $D$ vanishing on any $B$ lines $Kv_{ia}$ with distinct indices $i$ vanishes on $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
First work with homogeneous forms of degree $D$. The kernel of evaluation on the entire chart $(a,b,-P(a,b),\eta,1)$ over $\Q$ consists exactly of multiples of $F$. Vanishing for all rational $a,b,\eta$ gives a polynomial identity after substitution. Homogenizing, or equivalently inverting $w$, gives divisibility by $F$ in the localization. Since $w$ and $F$ are coprime this is divisibility in the polynomial ring. The quotient in degree $D$ has dimension $R$. Its dual is spanned by the rational point evaluations, since their common annihilator is zero. Hence for any prescribed $R$ indices a full-rank evaluation minor is a nonzero polynomial in the parameters.

On $W$ the same argument for all homogeneous forms of degree $D$ needs $B$ evaluations. For each selection of $B$ vectors with distinct indices $i$ the vectors vary independently. This gives a nonzero minor for that selection.

The basis conditions and (i) are nonempty open conditions in affine parameter space. For the core exclusions we need $t_{jb}$ nonzero on $u_i$ and on every $v_{ia}$ for $j\ne i$. As the $j$th basis of $W$ varies, the restriction of $t_{jb}$ to $W$ ranges over all nonzero linear forms. Since $t_{jb}(u_j)=0$, its value at $u_i$ is its value on the difference $u_i-u_j$. This difference is generically a nonzero vector of $W$. Each exclusion is therefore a proper algebraic condition to avoid, after clearing the basis determinants. Finitely many nonzero polynomials can be made simultaneously nonzero over $\Q$.

Exclude primes losing denominators, leading coefficients or any of the chosen nonzero determinants or evaluations. The dimension of the multiples of $F$ is unchanged and these multiples still vanish on the chart. This preserves the degree-$D$ conclusions. Take $|K|>D$, excluding small characteristics if necessary. Vanishing on an entire line separates homogeneous components by scaling. For a component of degree $e<D$, multiply by $w^{D-e}$ in (ii) and by $x^{D-e}$ on $W$ in (iii). Apply the degree-$D$ conclusions and cancel, using coprimality with $w$ in (ii) and the polynomial ring on $W$ in (iii).
\end{proof}

\subsection{Why changing the rules cannot avoid the increase}

For distinct $a,b\in\{1,\ldots,k\}$ write $T_i^{ab}=T_i\setminus\{t_{ia},t_{ib}\}$. By duality and Lemma~\ref{lem:interp}(i), the plane
\[
 M_i^{ab}= W\cap\bigcap_{t\in T_i^{ab}}\ker t
          =\langle v_{ia},v_{ib}\rangle
\]
projects isomorphically onto $K^2$ under $\pi$. When $k=3$, the set $T_i^{ab}$ consists of just one form. The two free directions in this plane will make one root enough to invalidate a proposed rule.

\begin{proof}[Proof of Theorem~\ref{thm:root}]
Take $m=R+B-1$, complete the core of Lemma~\ref{lem:interp} by Lemma~\ref{lem:completion} and choose integer representatives. Rescaling a row does not change its zero test. Include all sound visible rules of width at most $k$. They leave only the inputs $H_i$ to address. On such an input no visible rule can give a first new label, since each proper subset is closed. Thus the cost is positive.

\emph{Upper bounds.}
For $d\le h\le D$ introduce $Z$ with equation $F=0$ and the rules $T_i\to Z$. They are sound by homogeneity and $F(u_i)=0$. If $f$ has no root, then $Z,w$ force $x=y=0$. The premises $Z,w$ together with the $k-2$ labels of $T_i^{12}$ therefore force the origin by the projection isomorphism. Give this body every visible head.

Whether or not $f$ has a root, a second auxiliary $Y$ defined by the two equations $F=w=0$ follows from $Z,w$. The premises $Y$ and the $k-1$ labels in $T_i\setminus\{t_{i1}\}$ force a point on $Kv_{i1}$ with $P=0$. By Lemma~\ref{lem:interp}(i) only the origin is possible. This again gives every visible head, using exactly $k$ premises.

\emph{One auxiliary in an arbitrary presentation.}
Suppose a single auxiliary $X$ works. Run a derivation from each $H_i$, stopping at its first visible head outside $H_i$. Such a head is necessary since $H_i$ spans the whole list and $m\ge2$. Until this step the only label that can be added is $X$. Its first production uses at most $k$ members of $H_i$. Enlarge these premises to a $k$-subset solely to obtain a necessary semantic condition. Select one such subset per $i$. Soundness forces $X$ to contain either $Ku_i$ or one $Kv_{ia}$ according to the selection. The first new visible head must use $X$ with at most $k-1$ premises from $H_i$.

If at least $B$ selections are of the second kind, every defining equation of $X$ vanishes on $W$. The visible premise $w$ then implies $X$ everywhere. Substituting $w$ for $X$ in a first new deduction would give a sound visible deduction from at most $k$ members of $H_i$, an impossibility.

Otherwise at least $m-(B-1)=R$ selections give $Ku_i$. Each equation defining $X$ is divisible by $F$. For $h<d$ all these equations must be zero, so $X$ can be dropped from the deduction. This again contradicts closedness of the proper subsets. For $d\le h\le D$ we have at least the inclusion $\{F=0\}\subseteq X$.

\emph{Excluding every possible head when a root exists.}
Fix an index with selected line $Ku_i$ and let $\ell$ be the first visible head outside $H_i$. If its body omits $w$, then $u_i$ satisfies the body and violates $\ell$, since $T_i$ is closed. If the body uses $w$, it uses at most $k-2$ labels from $T_i$. Strengthen it, if necessary, to $X,w$ and $T_i^{ab}$ for some $a,b$. A counterexample to this strengthened rule also refutes the original one.

The restriction of $\ell$ to $M_i^{ab}$ is nonzero because $\{w\}\cup T_i^{ab}$ is closed. Over $\Q$ its kernel in this plane is spanned by
\[
                   r=\ell(v_{ib})v_{ia}-\ell(v_{ia})v_{ib}.
\]
The nonzero rational direction $\pi r$ cannot be a zero of $P$ because $f$ has no rational root. After completing the list, exclude primes losing any of the nonzero values $P(\pi r)$, for \emph{all} $i,a,b$ and \emph{all} heads outside $H_i$, including the added points. This is one finite exclusion independent of the field extension and the choice of rules.

Lift a nonzero representative of any projective zero of $P$ over $K$ to $M_i^{ab}$ by the projection isomorphism. It satisfies $F=0$, hence $X$, as well as $w$ and $T_i^{ab}$. It violates $\ell$ since its direction cannot be that of $r$. This rules out every one-auxiliary presentation when a root exists.
\end{proof}

\begin{corollary}[Cost below the degree of the root test]\label{cor:jump}
For any prescribed integer $N\ge2$ one can keep~\eqref{eq:root} and the same rank $k+1$ while requiring at least $N$ auxiliaries for every $1\le h<d$. The list and the exceptional set can depend on $N$.
\end{corollary}
\begin{proof}
Use $m=(N-1)(R+B-2)+1$. The proof for $d\le h\le D$ still works since $m-(B-1)\ge R$. For $h<d$, follow a derivation from $H_i$ until its first new visible label. Some earlier auxiliary must have a truth set not containing $W$. Otherwise every auxiliary in the last body could be replaced simultaneously by the single premise $w$, giving a forbidden visible implication.

Assign $i$ to the first such auxiliary $X$. In its production, every earlier auxiliary premise can again be replaced semantically by $w$. This leaves at most $k$ labels of $H_i$. Enlarge to a $k$-subset and select the resulting line as before. A fixed $X$ can receive at most $B-1$ indices of the $v$-type, since otherwise it contains $W$. It can receive at most $R-1$ of the $u$-type, since otherwise all its equations are zero. Each auxiliary thus receives at most $R+B-2$ indices, which proves the bound.
\end{proof}

\section{Realizing every order-reversing law}\label{sec:classify}

\subsection{Adding costs while preserving connectedness}

Let $L_i$ be lists on spaces $V_i$ over a common field. Choose a nonzero distinguished form $p_i$ in each. On $\bigoplus_i V_i$ extend all forms by zero off their summands and add one visible form $p_i-p_j$ for each edge of a forest on the indices. Denote this list by $L^*$. We give the restriction argument explicitly, since a global auxiliary is allowed to involve coordinates in every summand. Compare the decomposition bounds in~\cite[Theorem~2.1]{LiFlag}.

\begin{proposition}[Forest additivity]\label{prop:tree}
For $k\ge2$ and $D\ge1$,
\[
                         A_{k,D}(L^*;K)=\sum_i A_{k,D}(L_i;K).
\]
For a tree of connected lists the result is connected. If the lists are simple, so is $L^*$.
\end{proposition}

\begin{proof}
Use optimal local presentations with disjoint auxiliary labels. On each edge include the three binary implications in which any two zeros among $p_i,p_j,p_i-p_j$ imply the third. Given an input, close its local parts. On the kernel of the local input, the image of $p_i$ is either zero or $K$. Within a component of the supplied edges the distinguished values must agree. If one is forced to zero, the rules propagate that zero throughout the component. Otherwise the common value is arbitrary. Run the local rules with the forced zeros included.

Every local assignment satisfying these conditions extends to the component, since the other summands can realize the required scalar. Thus all forced local labels have been derived. An unsupplied edge joins different supplied components by acyclicity. Equality of their independent scalar values is forced exactly when both are forced to zero. This proves completeness.

For the reverse inequality, take any complete global presentation. Let $S_i$ consist of the auxiliary labels reached from all of $L_i$ alone whose truth sets do not contain the embedded $V_i$. These sets of labels are pairwise disjoint. Indeed every label reached from $L_j$ alone for $j\ne i$ holds everywhere on $V_i$, by soundness.

Restrict to $V_i$ the rules whose premises are all reached from the full $L_i$. Their heads are reached as well. Every nonlocal visible test becomes identically true or the test $p_i=0$, since a sign is immaterial. Identify copies of $p_i$, delete true premises and ignore true heads. Restore identically true local labels by empty-body rules. The only remaining auxiliaries belong to $S_i$, and restriction has preserved the degree and width bounds.

By monotonicity of forward chaining, any derivation from a subset of $L_i$ uses only the retained rules before these simplifications. The restricted rules replay it, with true labels available automatically. Every local consequence was already a global consequence of that same input. Hence $|S_i|\ge A_{k,D}(L_i;K)$. Summing proves the equality. Each edge forms a circuit with its two distinguished forms, and the supports of distinct edges are distinct pairs of summands. This gives the structural assertions.
\end{proof}

\subsection{One polynomial per level}

\begin{proof}[Proof of the converse in Theorem~\ref{thm:main}]
For normalized $\psi$ with maximum $t>0$, let
\[
         \mathcal D_s=\{[H]\in\Cyc(G):\psi([H])\ge s\},
                          \qquad 1\le s\le t .
\]
Each is a nonempty proper lower set. For each maximal class $[J]$ of $\mathcal D_s$, take the minimal polynomial of a primitive element of the fixed field $M^J/\Q$. Its distinct roots form the $G$-set $G/J$. No $J$ here equals $G$, since that would make the lower set the entire poset. Each polynomial therefore has degree at least two and no rational root. Translate the primitive elements by integers if necessary to keep the root sets disjoint within each level, avoiding finitely many differences at each step. Let $f_s$ be the product for level $s$.

The subgroup $H$ fixes a coset $gJ$ exactly when $g^{-1}Hg\le J$. Hence it fixes some root of $f_s$ exactly when $[H]\in\mathcal D_s$. Excluding denominators, ramification and discriminants as in Section~\ref{sec:nec}, we obtain simultaneously for every $s,j$
\[
      f_s\text{ has a root in }\F_{p^j}
                 \quad\Longleftrightarrow\quad \xi_{p,j}\in\mathcal D_s .
\]
Choose the common degree ceiling
\begin{equation}\label{eq:ceiling}
     D=\max_{1\le s\le t}\deg f_s
       =\max_{1\le s\le t}\ \sum_{[J]\text{ maximal in }\mathcal D_s}[G:J].
\end{equation}
Apply Theorem~\ref{thm:root} to each $f_s$ with this same ceiling. This uniformity matters because the larger allowed degree could otherwise reduce the cost in a block built for a smaller degree.

For the prescribed $k\ge3$, join the $t$ lists along a tree, using their integer rows $w$ as distinguished forms. Proposition~\ref{prop:tree} gives a simple connected list of rank $(k+1)t$ with cost
\[
             \sum_{s=1}^t(1+\1_{\mathcal D_s}(\xi_{p,j}))
                          = t+\psi(\xi_{p,j}).
\]
Exclude the union of the finitely many exceptional sets and primes losing visible ranks in the joined list. If $t=0$, the three forms $x,y,x+y$ give a connected rank-two example with cost zero.
\end{proof}

\Needspace{17\baselineskip}
\begin{example}[Two distinct thresholds]\label{ex:two}
Take $M=\Q(i,\sqrt2)$, with group $C_2\times C_2$. Use as first lower set the subgroups fixing $i$ or fixing $\sqrt2$, and as second lower set just the trivial subgroup. The two polynomials may be taken as
\[
 f_1=(T^2+1)(T^2-2),\qquad f_2=T^4-2T^2+9 .
\]
Indeed $i+\sqrt2$ has four distinct conjugates and satisfies $f_2$. With width three and degree bound four the connected rank-eight example has the following costs, outside the exceptional characteristics.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Elements of $\{i,\sqrt2\}$ in the field & $f_1$ has a root & $f_2$ has a root & Cost\\
\midrule
Neither & No & No & 2\\
Exactly one & Yes & No & 3\\
Both & Yes & Yes & 4\\
\bottomrule
\end{tabular}
\end{center}
Over prime fields ($j=1$) the three rows have densities $1/4,1/2,1/4$ by Chebotarev. Every even $j$ gives the last row.
\end{example}

\section{The sharp modulus for one auxiliary}\label{sec:period}

For a single auxiliary at rank $k+1$ we can control the extension degrees without using either the length of the list or a lower bound on $q$. A rule producing the auxiliary can be arranged to impose a condition on a line. A rule using it to produce a visible head then needs to be checked only on a plane.

\subsection{A single homogeneous degree on a union of lines}

For comparison, finite-field projective vanishing ideals and homogeneous reduction are treated in~\cite{BDG}. Here the equations may initially mix degrees. We need a fixed matrix over the base field that works over every finite extension, including fields of size at most $D$.

\begin{lemma}\label{lem:cone}
Let $u_1,\ldots,u_r$ be nonzero vectors in $\F_q^n$, with $r>0$. Write $\mu_D(x)$ for the row of monomials of total degree exactly $D\ge1$. For every $K=\F_{q^j}$,
\begin{equation}\label{eq:line}
 C_D\left(\bigcup_{i=1}^r Ku_i\right)
       =\{x\in K^n:\mu_D(x)\in\spn_K\{\mu_D(u_i):1\le i\le r\}\}.
\end{equation}
In particular a basis of the right kernel of the matrix with rows $\mu_D(u_i)$, computed over $\F_q$, gives homogeneous defining equations over every $K$.
\end{lemma}

\begin{proof}
Put $U=\bigcup_i Ku_i$. The right side is the common zero set of the homogeneous forms of degree $D$ vanishing at every $u_i$, since matrix kernels commute with scalar extension. They vanish on $U$ by homogeneity, which gives one inclusion.

Conversely suppose $x\notin C_D(U)$. There is a polynomial $g$ of degree at most $D$ vanishing on $U$ with $g(x)\ne0$. Its constant term is zero, and $x\ne0$. Put $Q=|K|$. Group the monomials of $g$ by their total degrees modulo $Q-1$, writing $g=\sum_{a=0}^{Q-2}g_{[a]}$. For $u\in U$ and $t\in K^\times$,
\[
                      0=g(tu)=\sum_{a=0}^{Q-2}t^a g_{[a]}(u).
\]
The polynomial in $t$ has degree at most $Q-2$ and $Q-1$ distinct roots. Thus each group vanishes on $U$, also when $Q=2$.

Choose a group with $g_{[a]}(x)\ne0$ and let $e$ be its largest total degree. In each monomial of smaller degree $b$, increase the exponent of one variable already present by $e-b$. This preserves the value at every point of $K^n$. Indeed $e-b$ is a multiple of $Q-1$, and at a zero of that variable the original monomial already vanishes. The result is a homogeneous form of degree $e$ separating $x$ from $U$. Multiplying by the $(D-e)$th power of a coordinate nonzero at $x$ gives the required degree-$D$ separator. Hence $x$ is outside the right side of~\eqref{eq:line}.
\end{proof}

The use of lines matters. On higher-dimensional subspaces pointwise vanishing can differ from formal vanishing, as $x^qy-xy^q$ on $\F_q^2$ shows.

\subsection{From rules to univariate equations}

\begin{proof}[Proof of Theorem~\ref{thm:period}]
Remove the common kernel as in Section~\ref{sec:nec}. We now work in dimension $k+1$. Use one auxiliary $X$, possibly unused, and include all sound visible rules of width at most $k$. These settle every input of rank at most $k$. Discard tautological rules with $X$ both in the body and as head.

\emph{Normalize both types of rule.}
For each remaining rule involving $X$, take a basis of its visible premises and include every enlargement of this basis to an independent set of the size shown below, keeping the auxiliary premise if present.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Rule & Number of visible premises & Common visible kernel\\
\midrule
$B\to X$ & $k$ & Line\\
$B\cup\{X\}\to\ell$ & $k-1$ & Plane\\
\bottomrule
\end{tabular}
\end{center}
Taking a basis preserves the kernel and enlargement can only shrink it. Soundness follows. The initial labels of a full-rank input span the dual space. Whenever an old rule is used, these labels can extend its available basis to the required size. One of the new rules is therefore applicable. This proves completeness by replaying the derivation. Smaller inputs already have their full visible closure. This argument allows loops and proportional visible labels.

\emph{Test one choice of rules.}
Enumerate the finitely many conservative skeletons in this form. Their combinatorial test is independent of $j$. The least interpretation of $X$ is $C_D$ of the union of the producing lines, by~\eqref{eq:least}. If there are no producers, $X$ is empty and every output involving it is sound. Otherwise Lemma~\ref{lem:cone} supplies a single system of homogeneous equations over $\F_q$.

For an output with visible head $\ell$, let $U$ be the plane cut out by its visible premises. If $\ell$ vanishes identically on $U$, the rule is sound. Otherwise a failure is a point of $U$ satisfying the least equations of $X$ with $\ell\ne0$. By homogeneity we can scale it to $\ell=1$. Choose $v,w\in U(\F_q)$ with $\ell(v)=1$ and $w$ spanning the kernel of $\ell$ on $U$. Substitution of $v+Tw$ gives univariate polynomials of degrees at most $D$ over $\F_q$.

If all of them vanish identically, the rule fails over every extension. Otherwise it fails precisely when their greatest common divisor has a root. A nonzero constant gives no failure. An irreducible factor of degree $e$ has a root in $\F_{q^j}$ exactly when $e\mid j$. A skeleton fails if some output fails at the least interpretation. The budget fails if every conservative skeleton fails. Thus budget failure is a positive Boolean combination of constants and conditions $e\mid j$ with $1\le e\le D$. These are all determined by $\gcd(j,M_D)$.

\emph{Sharpness.}
Fix $k\ge3$ and $2\le e\le D$. Lift a monic irreducible polynomial of degree $e$ over $\F_2$ to a monic integer polynomial $f$. It is irreducible over $\Q$ with separable reduction at $2$. Frobenius at $2$ therefore acts as an $e$-cycle. Chebotarev gives infinitely many primes with this cycle type. Apply Theorem~\ref{thm:root} with width $k$ and ceiling $D$. For infinitely many arbitrarily large primes the failure set is exactly the multiples of $e$. If a common modulus $m$ works, then $j=e$ and $j=\gcd(e,m)$ give the same answer. Thus $e\mid m$. This holds for each $e$ in the range. At $D=1$ the modulus is already one.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}[Cyclic extensions of prime-power degree]\label{cor:degree}
Let $M/\Q$ be cyclic of degree $n=\ell^a$ for a prime $\ell$ and $a\ge1$. For any fixed $k\ge3$, the minimum degree bound realizing
\[
               A_{k,D}(L;\F_{p^j})>1
               \quad\Longleftrightarrow\quad \Frob_p^j=1
                         \text{ in }\Gal(M/\Q)
\]
on one rank-$(k+1)$ integer list outside finitely many characteristics is $n$.
\end{corollary}
\begin{proof}
A primitive-element polynomial of $M$ realizes the test by Theorem~\ref{thm:root} since the action on its roots is regular. At arbitrarily large primes with generating Frobenius the failure set consists of the multiples of $n$. Comparing $j=n$ and $j=\gcd(n,M_D)$ forces $n\mid M_D$ by Theorem~\ref{thm:period}. Since $n$ is a prime power this requires $D\ge n$.
\end{proof}

\section{An explicit quadratic example}\label{sec:example}

Here are finite specifications and checks for~\eqref{eq:opening}. Take $k=3$, $f=T^2+1$, $D=d=2$ and $F=x^2+y^2+wz$. Formula~\eqref{eq:sizes} gives $R=9$ and $B=6$. Choose $m=14$. Use
\begin{align*}
 u_i&=(i,i^3,-i^2-i^6,1), &&1\le i\le14,\\
 v_{ia}&=(1,s,s^3,0), &&s=3i-3+a,\quad 1\le a\le3.
\end{align*}
Represent each core row by its primitive integer vector with first nonzero entry positive. In particular there are $43$ core rows, counting $w$ once. All the finite checks below use integer arithmetic.

\subsection{The core and the translations}

For each $i,a$, take the cross product $n$ of the first three coordinates of the other two $v$'s of the triple. Adjoin $-n\cdot(u_{i1},u_{i2},u_{i3})$ as fourth coordinate and take the primitive representative to obtain $t_{ia}$. Here $u_{ij}$ denotes coordinate $j$ of $u_i$. Each triple is a basis of $W$, since the determinant on the exponents $0,1,3$ is a Vandermonde determinant times the sum of the three parameters. Each projected pair is independent and $1+s^2\ne0$ over $\Q$.

The $56$ vectors $u_i,v_{ia}$ each annihilate precisely their prescribed three rows. To test the $u_i$ evaluations, form the matrix with rows
\[
       (x^2,xy,xz,xw,y^2,yz,yw,z^2,w^2)\big|_{u_i}.
\]
The omitted monomial $wz$ is determined by the equation $F=0$. All $\binom{14}{9}=2002$ nine-row determinants are nonzero. Their extreme absolute values, from smallest to largest, are
\[
                142045785771878142443520000,\qquad
                815642478802676193240660490321920000.
\]
For the $v$'s the quadratic monomials on $W$ restrict to the powers $0,1,2,3,4,6$ of $s$. The determinant for six distinct parameters is the Vandermonde determinant times their sum. Indeed replace the last column using the monic polynomial with those six roots. The coefficient on the fifth power is then the sum of the roots.

Set $\lambda(b)$ equal to the sum of the four entries of a core row $b$. Each value is nonzero. For every unordered pair take the primitive representative with first nonzero entry positive of
\[
                         \lambda(b')b-\lambda(b)b'.
\]
The $9\binom{14}{2}=819$ pairs across triples give seeds, and the other $84$ give translation directions. Use $c=1000003$ in~\eqref{eq:grid}. For every seed $z$ and every vector $h$ among the $56$ vectors above, the integer tests give
\[
                               z\cdot h\not\equiv0\pmod c .
\]
Here is a short way to reproduce the integer checks. In each row of the table start at $a=1$ and for each entry $b$ replace $a$ by the least nonnegative residue of $a|b|$ modulo $c$. In the first row omit only the three prescribed zeros per vector. These zeros follow from duality. Rows and seeds use the primitive representatives specified above.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Entries in the product & Count & Final residue\\
\midrule
Core pairings outside the prescribed zeros & $2240$ & $806228$\\
Values of $\lambda$ on core rows & $43$ & $675394$\\
Nine-row evaluation determinants & $2002$ & $180058$\\
Pairings of seeds with all $u_i,v_{ia}$ & $45864$ & $225506$\\
\bottomrule
\end{tabular}
\end{center}
A nonzero residue rules out a zero factor. All translated vectors have the same residues as their seeds. This proves regularity over $\Q$ for the entire construction. The translation term vanishes modulo $c$, so this calculation does not certify preservation of the rank table at the checking prime.

\subsection{A sufficient bound on the characteristic}

Keep one primitive representative per projective point of~\eqref{eq:grid}. Before removing duplicates there are $819\cdot2^{84}$ indices, so the formula is a compressed specification. The following bound avoids enumerating them. With $\|\cdot\|_\infty$ denoting the largest absolute coordinate, put
\[
 B_*=\max\left\{\max_{b\ {\rm core}}\|b\|_\infty,\
           \max_{z\ {\rm seed}}\|z\|_\infty+c\sum_\nu\|\delta_\nu\|_\infty\right\}
          =2241102819461958<2^{51}.
\]
This also bounds the primitive representatives. Every square minor of the completed matrix has absolute value at most $24 B_*^4$. For the head exclusions in Theorem~\ref{thm:root}, write $T_i^{ab}=\{t\}$ and let $\ell$ be any head outside $H_i$. Take the cross product of the first three coordinates of $t$ and $\ell$ and append zero. It spans $\ker w\cap\ker t\cap\ker\ell$. Its projected coordinates have absolute value at most $2B_*^2$, so the nonzero integer $P$ on that projection is at most $8B_*^4$.

Both bounds are less than $2^{210}$. The nine-row determinants above have absolute value below $2^{120}$. All Vandermonde factors and sums used above are nonzero integers of absolute value at most $237$. The entries of the $u_i,v_{ia}$ are below $2^{23}$ in absolute value, so their nonzero pairings with core rows are also preserved. Thus every prime
\[
                                  p>2^{210}
\]
suffices. The bound is deliberately coarse. For these primes $-1$ is a square in $\F_{p^j}$ exactly when $p^j\equiv1\pmod4$, proving~\eqref{eq:opening}. The very same list has cost one over $\Q$ and two over $\Q(i)$.

\Needspace{14\baselineskip}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\clearpage
\setlength{\bibsep}{5pt}

\end{document}